\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Growth of groups with virtually nilpotent quotients of unbounded Hirsch length},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Gg}{\mathfrak G}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\hd}{hd}
\DeclareMathOperator{\vb}{vb_1}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\St}{St}

\begin{document}

\title[Virtually nilpotent quotients of unbounded Hirsch length]{Growth of groups with virtually nilpotent quotients of unbounded Hirsch length}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} The mathematical arguments, all proofs and the text of this paper were generated by AI under the contributor's supervision.
OpenAI's ChatGPT supplied early arguments on residual classes, Hirsch length, cohomology and translations.
Anthropic's Claude developed these arguments, obtained the growth bound and wrote the first draft.
OpenAI Codex revised the proofs and literature review, strengthened the affine estimate, added the canonical quotient and wrote the Lean supplement.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $\gamma$ be the growth function of a finitely generated group $G$.
    If the virtually nilpotent quotients of $G$ have unbounded Hirsch length, we prove that the upper limit of $(\log\log\gamma(r))^4\log\log r/\log r$ is bounded below by a positive universal constant.
    This improves the exponent $5$ of Bartholdi, Tointon and Yadin, who asked whether $\gamma$ must dominate $\exp(r^\alpha)$ for some $\alpha>0$.
    The key estimate uses one irreducible representation of finite image with nonzero first cohomology.
    For each quotient in a family of unbounded Hirsch length, consider its action on the first complex homology of a nilpotent normal subgroup of finite index.
    We obtain $\gamma(r)\ge\exp(c\sqrt r)$ for all large $r$ if the irreducible constituents have bounded dimension or have soluble images of bounded Fitting height.
    If $\liminf_{r\to\infty}\log\gamma(r)/\sqrt r=0$, boundedness of the Hirsch lengths is equivalent to finiteness of the virtual first Betti number.
    Whenever the Hirsch lengths are bounded, a single virtually nilpotent quotient preserves the first Betti numbers of all finite-index subgroups.
    An example of Bartholdi and Erschler rules out $\alpha>0.7675$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a group with a finite generating set $S$, and let $\gamma_S(r)$ be the number of elements of $G$ which are products of at most $r$ elements of $S\cup S^{-1}$.
Gromov's theorem says that $\gamma_S$ is bounded by a polynomial if and only if $G$ is virtually nilpotent.
For growth functions we write $f\preceq g$ if $f(r)\le g(ar)$ for some positive integer $a$ and all sufficiently large $r$.
We write $f\prec g$ if $f\preceq g$ and $g\not\preceq f$.
Grigorchuk's gap conjecture \cite{Gr2014} asserts that $\gamma_S(r)\prec\exp(\sqrt r)$ implies virtual nilpotence.
This is known for residually nilpotent groups \cite{Gr1989,LM1991,Gr2014}.
For residually soluble groups Eberhard and Maini \cite[Theorem 1.1]{EM2025} proved virtual nilpotence under the hypothesis $\log\gamma_S(r)=o(r^{1/4})$.
This gives the conjecture with any exponent strictly below $1/4$.
Gupta \cite[Theorem 1.2]{Gu2026} gives a single-radius criterion with exponent $1/256$ for a class including residually soluble groups.
For general groups the conjecture remains open for every positive exponent.

One way to look at a possible counterexample is through its virtually nilpotent quotients.
For a finitely generated group $G$ let
$$
\hd(G)=\sup\{h(G/K): K\trianglelefteq G,\ G/K\text{ virtually nilpotent}\}\in\{0,1,\ldots,\infty\},
$$
where $h$ is the Hirsch length.
Grigorchuk \cite{Gr2026} proved that a group of intermediate growth either has a finitely generated subgroup with a just-infinite quotient of intermediate growth, or has a quotient $Q$ of intermediate growth with $\hd(Q)=\infty$ and further special properties.
Bartholdi, Tointon and Yadin \cite{BTY2026} proved that $\hd(G)=\infty$ is impossible when
\begin{equation}\label{eq:bty}
    \limsup_{r\to\infty}\frac{(\log\log\gamma_S(r))^{5}\,\log\log r}{\log r}\le\varepsilon,
\end{equation}
where $\varepsilon>0$ is a universal constant.
For groups of subexponential growth their dimension \cite[Definition 3.5]{BTY2026} uses the degree of polynomial growth of the quotients in place of Hirsch length.
For a virtually nilpotent quotient of Hirsch length $h$ this degree lies between $h$ and $h^2$ by the Bass--Guivarc'h formula, so the two suprema are finite together.
For groups of exponential growth they set the dimension equal to infinity by convention.
The growth bounds in question hold automatically in that case.
Thus \cite[Question 4.4]{BTY2026} asks, equivalently, whether $\hd(G)=\infty$ implies $\gamma_S(r)\succeq\exp(r^\alpha)$ for some $\alpha>0$, perhaps for $\alpha=1/2$.
We improve the bound and answer the question in several cases.
All logarithms are natural.

\subsection{A bound for one representation}

By a \emph{representation} we mean a finite-dimensional complex one, and $H^1(G,V)$ is the first cohomology group.
If $\rho:G\to\GL(V)$ has finite image, then $H^1(G,V)\ne0$ means that $G$ has an affine action on $V$ with linear part $\rho$ and without fixed points.
The \emph{rank} of an alternating group is its degree, that of a simple group of Lie type is its untwisted Lie rank, and the other finite simple groups have rank $1$.

\begin{theorem}\label{th:one}
    There is a universal constant $C$ with the following property.
    Let $G$ be a group with a finite generating set $S$, and let $\rho:G\to\GL(V)$ be an irreducible representation with finite image such that $H^1(G,V)\ne0$ and $d=\dim V\ge3$.
    Then there is a positive integer $r$ such that
    $$
    \gamma_S(r)\ge2^d
    \qquad\text{and}\qquad
    \log r\le C(\log d)^4\log\log d .
    $$
    If all nonabelian composition factors of $\rho(G)$ have rank at most $k$, then one can take $r\le C_kd^{C_k}$, where $C_k$ depends only on $k$.
\end{theorem}

The constants do not depend on $G$, on $S$ or on the order of $\rho(G)$.
The proof uses the diameter bounds of Eberhard, Maini, Sabatini and Tracey \cite{EMST2026} for transitive permutation groups.
To apply them we show in Lemma~\ref{lem:trans} that a finite irreducible linear group of degree $d$ has an abelian normal subgroup such that the quotient is a \emph{transitive} permutation group of degree polynomial in $d$.
Nikolov and Pyber \cite[Theorem 4]{NP2011} give a quadratic bound without the transitivity requirement.
To obtain transitivity we use their primitive case and decompose the projective action into tensor factors.

\begin{theorem}\label{th:four}
    There is a universal constant $\varepsilon>0$ such that every finitely generated group $G$ with $\hd(G)=\infty$ satisfies
    \begin{equation}\label{eq:four}
        \limsup_{r\to\infty}\frac{(\log\log\gamma_S(r))^{4}\,\log\log r}{\log r}>\varepsilon
    \end{equation}
    for every finite generating set $S$.
\end{theorem}

For the rest of the paper fix a choice of $\varepsilon$ in Theorem~\ref{th:four}.
We say that an infinite $G$ has \emph{small growth} if \eqref{eq:four} fails for some finite generating set $S$, and include all finite groups by convention.
Quotients and finitely generated subgroups of groups of small growth have small growth, since the upper limit does not increase when $\gamma_S(r)$ is replaced by $\gamma_S(ar)$ with $a$ fixed.
The next statement was proved in \cite[Theorem 2.7 and Corollary 1.1]{BTY2026} under the stronger assumption \eqref{eq:bty}.
A group is \emph{virtually indicable} if it has a subgroup of finite index with a homomorphism onto $\Z$.

\begin{corollary}\label{cor:red}
    The following are equivalent.
    \begin{enumerate}
        \item Every finitely generated group of small growth is virtually nilpotent.
        \item Every infinite finitely generated group of small growth is virtually indicable.
        \item Every just-infinite finitely generated group of small growth is virtually indicable.
    \end{enumerate}
\end{corollary}

\subsection{Classes of finite linear groups}

For $0<\beta\le1$ and an infinite set $J$ of positive integers we say that $G$ is \emph{$\beta$-slow along $J$} if
$$
\lim_{r\to\infty,\ r\in J}\frac{\log\gamma_S(r)}{r^\beta}=0 .
$$
If this holds along the set of all positive integers, we say that $G$ is \emph{$\beta$-slow}.
Let $\X$ be a class of groups closed under subgroups and isomorphisms.
A group is \emph{residually $\X$} if its elements different from $1$ are separated from $1$ by homomorphisms to groups in $\X$.
We call $\X$ a \emph{$\beta$-gap class} if every finitely generated residually $\X$ group which is $\beta$-slow is virtually nilpotent.
We call it a \emph{strong $\beta$-gap class} if the same holds for groups which are $\beta$-slow along some infinite set.
Equivalently, for a strong gap class every finitely generated residually $\X$ group is virtually nilpotent or satisfies $\gamma_S(r)\ge\exp(cr^\beta)$ for some $c>0$ and all large $r$.
For classes $\X,\Y$ let $\X\circ\Y$ be the class of groups $E$ with a normal subgroup $K$ such that $K$ is residually $\X$ and $E/K$ is residually $\Y$.

\begin{theorem}\label{th:prod}
    Let $0<\beta\le1$.
    If $\X$ and $\Y$ are $\beta$-gap classes, then so are $\X\circ\Y$ and $\X\cup\Y$.
    The same holds for strong $\beta$-gap classes.
\end{theorem}

Nilpotent groups form a strong $1/2$-gap class by the theorem of Grigorchuk, Lubotzky and Mann.
Theorem~\ref{th:prod} therefore gives the gap conjecture for further residual classes.

\begin{corollary}\label{cor:classes}
    Let $D,e,s$ be positive integers, and let $\mathcal E$ be the class of groups $E$ with a series
    $$
    E=E_0\trianglerighteq E_1\trianglerighteq\cdots\trianglerighteq E_s=1
    $$
    in which every factor $E_{i-1}/E_i$ is nilpotent, or is a finite group of exponent dividing $e$, or embeds in a product of linear groups of degree at most $D$ over arbitrary fields.
    Then $\mathcal E$ is a strong $1/2$-gap class.
    If soluble factors are also allowed, then the resulting class is a $1/4$-gap class.
\end{corollary}

For example, the first part applies to finite soluble groups of Fitting height at most $s$, with no restriction on ranks.
Eberhard and Maini \cite[Theorem 2.6]{EM2025} treated finite soluble groups whose self-centralizing chief factors have bounded rank, and by \cite[Theorem 2.3]{EM2025} these have bounded Fitting height.
The second part applies to finite groups with a series of bounded length whose factors are soluble or are direct products of nonabelian simple groups of bounded rank, because such simple groups have faithful linear representations of bounded degree.
For a group separated by finite quotients with composition factors of bounded rank, \cite[Theorem 1.10]{EMST2026} gives a positive exponent without a bound on the length of the series.

We now return to groups with $\hd(G)=\infty$.
If $Q$ is a finitely generated virtually nilpotent group and $L$ is a nilpotent normal subgroup of finite index, then $Q$ acts by conjugation on
$$
V_L=(L/[L,L])\otimes_\Z\C
$$
through the finite group $Q/L$.

\begin{theorem}\label{th:dim}
    Let $0<\beta\le1/2$ and let $\X$ be a strong $\beta$-gap class.
    Let $G$ be a finitely generated group with virtually nilpotent quotients $Q_1,Q_2,\ldots$ of unbounded Hirsch length, and let $L_i$ be a nilpotent normal subgroup of finite index in $Q_i$.
    If the image of $G$ in $\GL(V)$ belongs to $\X$ for every $i$ and every irreducible constituent $V$ of $V_{L_i}$, then $\gamma_S(r)\ge\exp(cr^\beta)$ for some $c>0$ and all large $r$.
    If $\X$ is only a $\beta$-gap class, then $G$ is not $\beta$-slow.
\end{theorem}

By Corollary~\ref{cor:classes} this answers \cite[Question 4.4]{BTY2026} affirmatively, with $\alpha=1/2$, when the constituents have bounded dimension or when their images are soluble of bounded Fitting height.
Neither the indices $[Q_i:L_i]$ nor the nilpotency classes need to be bounded.

\subsection{Virtual first Betti number}

Let $b_1(H)=\dim_\C\Hom(H,\C)$, and let $\vb(G)$ be the supremum of $b_1(H)$ over the subgroups $H$ of finite index in $G$.
It is easy to see that $\vb(G)\le\hd(G)$.
A bound for $\vb(G)$ does not immediately give one for $\hd(G)$, since the Hirsch length of a nilpotent group is not bounded in terms of its first Betti number.
Under slow growth it does.

\begin{theorem}\label{th:betti}
    Let $G$ be a finitely generated group with
    $$
    \liminf_{r\to\infty}\frac{\log\gamma_S(r)}{\sqrt r}=0 .
    $$
    The following are equivalent.
    \begin{enumerate}
        \item $\hd(G)<\infty$.
        \item $\vb(G)<\infty$.
        \item There is a common bound for $\dim V$ over all irreducible representations $V$ of $G$ with finite image and $H^1(G,V)\ne0$.
        \item There are finitely many such representations up to isomorphism.
        \item There is a finitely generated normal subgroup $N$ such that $G/N$ is virtually nilpotent and $\vb(N)=0$.
    \end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:dich}
    Let $0<\beta\le1/2$.
    Every finitely generated $\beta$-slow group is virtually nilpotent if and only if both of the following hold.
    \begin{enumerate}
        \item Every infinite finitely generated $\beta$-slow group is virtually indicable.
        \item Every finitely generated $\beta$-slow group has finite virtual first Betti number.
    \end{enumerate}
\end{corollary}

Thus the assertion in \cite[Question 4.4]{BTY2026} with $\alpha=1/2$ is equivalent to finiteness of $\vb(G)$ for all groups satisfying the growth hypothesis of Theorem~\ref{th:betti}.
For groups of small growth this finiteness follows from Theorem~\ref{th:four}.
In Proposition~\ref{prop:canonical} we show that finite $\hd(G)$ alone gives a canonical quotient which preserves the first Betti numbers of all finite-index subgroups.
The representations of unbounded dimension in a possible counterexample have complicated images.

\begin{theorem}\label{th:finite}
    Let $0<\beta\le1$, let $\X$ be a strong $\beta$-gap class and let $G$ be a finitely generated group which is $\beta$-slow along some infinite set.
    Then, up to isomorphism, $G$ has only finitely many irreducible representations $V$ with finite image in $\X$ and $H^1(G,V)\ne0$, and the sum of $\dim V\cdot\dim H^1(G,V)$ over them is finite.
\end{theorem}

Finally, $\hd(G)=\infty$ does occur in intermediate growth.
In Section~\ref{sec:example} we check that a permutational wreath product studied by Bartholdi and Erschler \cite{BE2012} is residually virtually abelian and has $\hd=\infty$.
Its growth is equivalent to $\exp(r^{\alpha_0}\log r)$, where $\alpha_0\approx0.7674$.
So the exponent in \cite[Question 4.4]{BTY2026} cannot be larger than $\alpha_0$.
The example also answers two parts of a problem of Grigorchuk \cite[Problem 2]{Gr2026}.

\section{Slow growth and virtually nilpotent quotients}\label{sec:prelim}

We collect standard facts.
The property of being $\beta$-slow along $J$ does not depend on $S$ up to a change of $J$.
More precisely, if $H$ is a quotient or a finitely generated subgroup of $G$, with a finite generating set $T$, then there is a positive integer $a$ with $\gamma_T(r)\le\gamma_S(ar)$ for all $r$.
If $G$ is $\beta$-slow along $J$, then $H$ is $\beta$-slow along $\{\lfloor r/a\rfloor:r\in J,\ r\ge a\}$, and along all positive integers if $J$ is the set of all of them.
Since $\log\gamma_S$ is subadditive, $\log\gamma_S(r)/r$ has a limit, so a group which is $\beta$-slow along an infinite set with $\beta\le1$ has subexponential growth.

\begin{lemma}\label{lem:ext}
    Let $G$ be a finitely generated group of subexponential growth and let $N$ be a normal subgroup such that $G/N$ is virtually nilpotent.
    \begin{enumerate}
        \item $N$ is finitely generated.
        \item If $N$ is virtually nilpotent, then so is $G$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Choose a torsion-free nilpotent subgroup of finite index in $G/N$ and let $G_0$ be its preimage.
    Refining a central series of $G_0/N$ with free abelian factors gives a subnormal series from $N$ to $G_0$ with infinite cyclic factors.
    Apply Milnor's lemma in the form of \cite[Lemma 3.1]{EM2025} successively down this series.
    This gives (1).
    Part (2) is Chou's extension lemma \cite[Lemma 3.1]{Ch1980}.
\end{proof}

We use that subgroups and quotients of finitely generated virtually nilpotent groups are finitely generated and virtually nilpotent, and that $h$ is additive in extensions of such groups, vanishes exactly on finite groups and does not increase for subgroups.

\begin{lemma}\label{lem:kernel}
    Let $Q$ be a finitely generated virtually nilpotent group, let $L$ be a nilpotent normal subgroup of finite index, and let $M$ be the kernel of the action of $Q$ on $V_L$.
    If $L$ has class at most $c$, then $M$ has a finite subgroup $E$, normal in $Q$, such that $M/E$ is torsion-free nilpotent of class at most $c$.
\end{lemma}

\begin{proof}
    We argue by induction on $c$.
    For $c=0$ the group $Q$ is finite and we take $E=M$.
    Let $c\ge1$ and put $C=\gamma_c(L)$, the $c$th term of the lower central series.
    The abelian group $C$ is finitely generated.
    Multilinearity of commutators modulo $\gamma_{c+1}(L)=1$ gives a surjective $Q$-map
    $$
    V_L^{\otimes c}\to C\otimes_\Z\C .
    $$
    Thus $M$ centralizes $C$ modulo its finite torsion subgroup $T$.

    The image of $M$ in $Q/C$ acts trivially on $V_{L/C}$.
    Intersect this image with the finite normal subgroup given by induction for $Q/C$ and $L/C$, and denote the intersection by $A/C$.
    Then $A$ is normal in $Q$, $A/C$ is finite, and $M/A$ is torsion-free nilpotent of class at most $c-1$.
    The subgroup $C/T$ is central of finite index in $A/T$.
    By Schur's theorem $[A/T,A/T]$ is finite, so $[A,A]$ is finite as well.
    The preimage $E$ in $A$ of the torsion subgroup of the finitely generated group $A/[A,A]$ is therefore finite and characteristic in $A$.
    In particular $E$ is normal in $Q$ and contains $T$.
    Now $A/E$ is free abelian and $M$ centralizes the finite-index subgroup $CE/E$.
    Hence $A/E$ is central in $M/E$, which proves the assertion.
\end{proof}

Compare \cite[Proposition 6.12]{BTY2026}, where the required finite linear quotient is obtained from a torsion-free subgroup.
Here we need the kernel of the particular action on $V_L$.
The next lemma relates first cohomology to subgroups of finite index.
Let $\operatorname{Irr}_1(G)$ be the set of isomorphism classes of irreducible representations $V$ of $G$ with finite image and $H^1(G,V)\ne0$.

\begin{lemma}\label{lem:coh}
    Let $G$ be a finitely generated group.
    \begin{enumerate}
        \item If $H$ is a normal subgroup of finite index acting trivially on an irreducible representation $V$, then $H^1(G,V)\cong\Hom_G(H_1(H,\C),V)$.
        \item If $H$ is a normal subgroup of finite index, then
        $$
        b_1(H)=\sum\dim V\cdot\dim H^1(G,V),
        $$
        where $V$ runs through the irreducible representations of $G/H$.
        In particular
        $$
        \vb(G)=\sum_{V\in\operatorname{Irr}_1(G)}\dim V\cdot\dim H^1(G,V).
        $$
        \item $\vb(G)\le\hd(G)$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Since $G/H$ is finite, the inflation-restriction sequence shows that
    $$
    H^1(G,V)\cong H^1(H,V)^{G/H},
    \qquad
    H^1(H,V)=\Hom(H,V).
    $$
    This is (1).
    The representation $H_1(H,\C)$ of $G/H$ is a direct sum of irreducible ones, and by (1) the multiplicity of $V$ is $\dim H^1(G,V)$.
    This is the first formula in (2).
    The number $b_1$ does not decrease when we pass to a subgroup of finite index, so $\vb(G)$ is the supremum over normal subgroups.
    Finitely many representations with finite image are trivial on a common normal subgroup of finite index, and the second formula follows.
    For (3) let $H$ be normal of finite index and let $I$ be the kernel of the map from $H$ to $H/[H,H]$ modulo torsion.
    Then $I$ is normal in $G$ and $G/I$ is virtually abelian with $h(G/I)=b_1(H)$.
\end{proof}

\section{Transitive quotients of irreducible linear groups}\label{sec:trans}

A faithful permutation action need not have a faithful orbit.
We first explain how to overcome this obstruction for primitive linear groups.
Throughout, a primitive linear group is irreducible and preserves no nontrivial direct sum decomposition up to permutation of the summands.

\begin{lemma}\label{lem:trans}
    There is a universal constant $C_0$ such that every finite irreducible group $F\le\GL_d(\C)$ has an abelian normal subgroup $K$ for which $F/K$ has a faithful transitive permutation action of degree at most $d^{C_0}$.
\end{lemma}

\begin{proof}
    By \cite[Theorem 2.4]{NP2011}, if $P_0\le\GL(W)$ is finite and primitive, its projective image $P=P_0/Z(P_0)$ has a faithful permutation action of degree at most $c_0 e^2$, where $e=\dim W$ and $c_0$ is absolute.
    Choose $C_0\ge2$ so that $c_0 e^2\le e^{C_0}$ for $e\ge2$.
    We prove by induction on $e$ that $P$ has a subgroup of index at most $e^{C_0}$ with trivial core, that is, containing no nontrivial normal subgroup of $P$.
    This is clear for $P=1$, in particular for $e=1$.

    Let $M$ be a minimal nontrivial normal subgroup of $P$, and $R$ its preimage in $P_0$.
    The isotypic components of $W$ under $R$ are permuted by $P_0$, so primitivity implies that there is just one.

    \emph{The restriction to $R$ is irreducible.}
    The centralizer $C_P(M)$ embeds into $\Hom(M,\C^\times)$ by the map
    $$
    \bar x\mapsto\bigl(\bar y\mapsto [x,y]\bigr),
    \qquad x\in P_0,\quad y\in R ,
    $$
    where bars denote projective images.
    Indeed, these commutators are scalars, independent of the lifts and multiplicative in each variable.
    Injectivity follows from Schur's lemma for $R$.
    If $M$ is nonabelian, it is perfect by minimality, and the centralizer is trivial.
    If $M$ is abelian, the centralizer contains $M$ and has order at most $|\Hom(M,\C^\times)|=|M|$, hence equals $M$.
    In both cases $M$ is the unique minimal nontrivial normal subgroup of $P$, since distinct such subgroups commute and intersect trivially.
    In the action of \cite[Theorem 2.4]{NP2011} take a point moved by $M$.
    Its stabilizer has trivial core and the required index.

    \emph{The restriction to $R$ is reducible.}
    Write $W=U\otimes D$, with $R$ acting irreducibly on $U$ and trivially on the multiplicity space $D$.
    Both dimensions are less than $e$, since $R$ does not consist of scalars.
    Each $x\in P_0$ acts as $a_x\otimes b_x$.
    Indeed, the representation of $R$ on $U$ is equivalent to its conjugate by $x$, so we may choose an intertwiner $a_x$ on $U$.
    Then $(a_x^{-1}\otimes 1)x$ centralizes $R$ and is of the form $1\otimes b_x$ by Schur's lemma.

    The two factors are unique up to reciprocal scalars, so their projective classes depend only on the class of $x$ and multiply componentwise.
    This embeds $P$ into $P_U\times P_D$, where $P_U\le\PGL(U)$ and $P_D\le\PGL(D)$ are the two projections.
    Their full preimages in the respective special linear groups are finite, since the scalar kernels are finite.
    They are primitive, since an invariant subspace or a permuted decomposition in either factor would give one in $W$ by tensoring with the other factor.
    By induction choose subgroups with trivial core in $P_U$ and $P_D$.
    The intersection of their inverse images in $P$ has index at most
    $$
    (\dim U)^{C_0}(\dim D)^{C_0}=e^{C_0}.
    $$
    Every normal subgroup of $P$ contained in this intersection has trivial projection to both factors, so the core is trivial.

    Finally, write $\C^d=W_1\oplus\cdots\oplus W_b$ with the summands permuted transitively by $F$ and $e=\dim W_1$ minimal.
    The stabilizer $F_1$ of $W_1$ induces a primitive group on it.
    Indeed, translating a proper invariant subspace would contradict irreducibility, and translating a finer decomposition would contradict minimality.
    Pull back the subgroup just constructed in the projective image to a subgroup $H\le F_1$.
    Its index in $F$ is at most $be^{C_0}\le d^{C_0}$.
    The core $K$ of $H$ in $F$ has trivial projective image on $W_1$, since this image is normal in the projective image of $F_1$.
    Thus $K$ acts by scalars on each $W_i$ and is abelian.
    The action of $F/K$ on $F/H$ has the required properties.
\end{proof}

\section{Growth from one representation}\label{sec:one}

Let $F=\rho(G)$ and let $K\le F$ be abelian.
Write $\Delta$ for the least integer such that every right coset $Kf$ contains the image of a word of length at most $\Delta$.
For normal $K$ this is the Cayley diameter of $F/K$ with respect to the images of $S\cup S^{-1}$.
We first give an estimate which does not require normality.

\begin{proposition}\label{prop:aff}
    Let $G,S,V,\rho,d$ be as in Theorem~\ref{th:one}, allowing any $d\ge1$.
    With $K$ and $\Delta$ as above, for all integers $1\le k\le d$ and $m\ge1$ we have
    $$
    \gamma_S\bigl(k(m(8\Delta+4)+k-1)\bigr)\ge(m+1)^k .
    $$
\end{proposition}

\begin{proof}
    Let $b:G\to V$ be a cocycle representing a nonzero class.
    Thus $b(xy)=b(x)+\rho(x)b(y)$, and the affine action $\alpha(g)v=b(g)+\rho(g)v$ has no fixed point.
    Some $t\in\ker\rho$ satisfies $b(t)\ne0$, for otherwise the action would factor through $F$ and the average of a finite orbit would be fixed.
    Since $b(gxg^{-1})=\rho(g)b(x)$ for $x\in\ker\rho$, the translations $b(\ker\rho)$ span $V$ by irreducibility.

    Put $H=\rho^{-1}(K)$.
    Shortest representatives of the right cosets of $H$ give Schreier generators $Y$ for $H$ of length at most $2\Delta+1$.
    We claim that there is a $z\in\ker\rho$ with $b(z)\ne0$ and $|z|\le8\Delta+4$.
    If some two elements of $\alpha(Y)$ do not commute, take the commutator of their lifts in $Y$.
    Its linear part is trivial since $K$ is abelian.
    Otherwise $\alpha(H)$ is abelian, so every element of $K$ fixes $b(\ker\rho)$ pointwise.
    Hence $K=1$, and some element of $Y$ acts by a nonzero translation since $t\in H$.

    Choose successively $g_0,\ldots,g_{k-1}$ with $|g_i|\le i$ so that the vectors $\rho(g_i)b(z)$ are independent.
    Start with $g_0=1$.
    At each later step the span is nonzero and proper, so some generator or inverse sends a previously chosen vector outside the span.
    Left multiplication by that letter gives the next $g_i$.
    For integers $0\le a_i\le m$ the products
    $$
    \prod_{i=0}^{k-1}g_i z^{a_i}g_i^{-1}
    $$
    act by translations with distinct vectors $\sum_i a_i\rho(g_i)b(z)$.
    Taking powers before conjugation bounds the length by
    $$
    \sum_{i=0}^{k-1}(m|z|+2i)\le k\bigl(m(8\Delta+4)+k-1\bigr).
    $$
\end{proof}

The accompanying Lean file \texttt{E006Hirsch.lean} proves Proposition~\ref{prop:aff} in the fixed-point formulation over any field of characteristic zero.
The result \texttt{Hirsch.affineBall} takes as input the word length axioms, stability criterion for irreducibility, cocycle identity, absence of a common fixed point, finiteness of the linear image and the coset bound.
It counts elements in any finite set containing the indicated ball.

For comparison, \cite[Theorem 6.10]{BTY2026} gives a bound in terms of the full Hirsch length, growth degree and derived length of the finite quotient when the latter is soluble.
Proposition~\ref{prop:aff} uses one constituent and a coset radius.
The finite image need not be soluble.

\begin{proof}[Proof of Theorem~\ref{th:one}]
    Take $K$ from Lemma~\ref{lem:trans} for $F=\rho(G)$, so that $F/K$ is a transitive permutation group of degree $n\le d^{C_0}$.
    If an alternating group of degree $a\ge5$ occurs as a composition factor of $F/K$, then $a!/2\le |F/K|\le n!$, hence $a\le n$.
    By \cite[Corollary 1.6]{EMST2026} we have
    $$
    \log(1+\Delta)\le C\log n\bigl((\log\log n)^2+(\log n)^3\log\log n\bigr)
    \le C'(\log d)^4\log\log d,
    $$
    where for small $n$ the middle term is replaced by a constant.
    If the nonabelian composition factors of $F$ have rank at most $k$, then the same holds for $F/K$, and $\Delta\le C_kn^{C_k}$ by \cite[Corollary 1.5]{EMST2026}.
    The full-dimensional case of Proposition~\ref{prop:aff} with $m=1$ gives the result with $r=d(8\Delta+d+3)$.
\end{proof}

\begin{remark}
    Suppose that only the alternating composition factors of $\rho(G)$ have bounded degree.
    Then \cite[Corollary 1.6]{EMST2026} gives $\log r\le C\log d(\log\log d)^2$ with $C$ depending on this degree.
    If $\rho(G)$ is soluble, one can use $\Delta\le Cn^5$ from \cite[Theorem 1.7]{EMST2026}.
    A polynomial diameter bound for all transitive permutation groups would make $r$ polynomial in $d$ in general.
    By \cite[Corollary 1.5]{EMST2026} this would follow from Babai's conjecture.
\end{remark}

\section{Products of gap classes}\label{sec:prod}

\begin{proof}[Proof of Theorem~\ref{th:prod}]
    We write the proof for strong gap classes.
    For the other version take the set of all positive integers for $J$ everywhere.
    The classes $\X\circ\Y$ and $\X\cup\Y$ are closed under subgroups.
    Let $G$ be finitely generated and $\beta$-slow along $J$.

    Let $G$ be residually $\X\circ\Y$.
    Let $N$ be the intersection of the kernels of all homomorphisms from $G$ to groups in $\Y$.
    Then $G/N$ is residually $\Y$ and $\beta$-slow along an infinite set, so it is virtually nilpotent.
    By Lemma~\ref{lem:ext}(1) the group $N$ is finitely generated, hence $\beta$-slow along an infinite set.
    We show that $N$ is residually $\X$.
    Let $1\ne g\in N$.
    There is a homomorphism $\varphi:G\to E$ with $\varphi(g)\ne1$ and $E\in\X\circ\Y$.
    Let $E'$ be a normal subgroup of $E$ such that $E'$ is residually $\X$ and $E/E'$ is residually $\Y$.
    The image of $N$ in $E/E'$ is trivial by the definition of $N$, so $\varphi(N)\le E'$ and $\varphi(g)$ is separated from $1$ by a homomorphism of $\varphi(N)$ to a group in $\X$.
    Hence $N$ is virtually nilpotent, and $G$ is virtually nilpotent by Lemma~\ref{lem:ext}(2).

    Let $G$ be residually $\X\cup\Y$, and let $N_\X$ and $N_\Y$ be the intersections of the kernels of homomorphisms to groups in $\X$ and in $\Y$.
    Then $G/N_\X$ and $G/N_\Y$ are virtually nilpotent and $N_\X\cap N_\Y=1$.
    So $G$ embeds in the product of two virtually nilpotent groups.
\end{proof}

We now list the classes with which one can start.

\begin{lemma}\label{lem:start}
    \begin{enumerate}
        \item Nilpotent groups form a strong $1/2$-gap class.
        \item Linear groups of degree at most $D$ over arbitrary fields form a strong $1$-gap class.
        \item Finite groups of exponent dividing $e$ form a strong $1$-gap class.
        \item Soluble groups form a $1/4$-gap class.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Part (1) is due to Grigorchuk \cite{Gr1989} and Lubotzky and Mann \cite{LM1991}.
    For the strong version see the discussion after \cite[Theorem 5.3]{Gr2014} and \cite[Section 5]{EM2025}.
    Part (4) is \cite[Theorem 1.1]{EM2025}.
    In (3) a finitely generated group separated by finite groups of exponent dividing $e$ is residually finite of exponent dividing $e$.
    By the restricted Burnside theorem its finite quotients have bounded order, so there are only finitely many possible kernels and the group is finite.
    Here we use the general theorem, with Zelmanov's solution \cite{Ze1990,Ze1991} of the prime power cases.

    For (2) let $G$ be finitely generated, of subexponential growth and residually linear of degree at most $D$.
    We may assume that all representations have degree $D$.
    Let $R$ be the commutative ring generated by the entries of matrices assigned to the generators of $G$ and to their inverses, subject to all relations of $G$.
    It is noetherian, so it has finitely many minimal prime ideals $\mathfrak p_1,\ldots,\mathfrak p_m$.
    Let $\rho_i$ be the resulting representation of $G$ over the field of fractions of $R/\mathfrak p_i$.
    Every representation $G\to\GL_D(k)$ comes from a homomorphism $R\to k$, whose kernel is prime and contains some $\mathfrak p_i$.
    So it is trivial on $\ker\rho_i$, and $\bigcap_i\ker\rho_i=1$.
    Each $\rho_i(G)$ is linear, finitely generated and of subexponential growth, so it is virtually nilpotent by the Tits alternative \cite{Ti1972} and the theorem of Milnor and Wolf \cite{Mi1968,Wo1968}.
    Hence $G$ embeds in a finite product of virtually nilpotent groups.
\end{proof}

A strong $\beta$-gap class is a strong $\beta'$-gap class for $0<\beta'\le\beta$, because $r^{\beta'}\le r^\beta$.

\begin{proof}[Proof of Corollary~\ref{cor:classes}]
    Let $\X$ be the union of the classes in Lemma~\ref{lem:start}(1)--(3).
    By Theorem~\ref{th:prod} and induction on $s$, the class $(\cdots(\X\circ\X)\circ\cdots)\circ\X$ with $s$ factors is a strong $1/2$-gap class.
    It contains $\mathcal E$, with $E_1$ as the normal subgroup in the last step.
    A subclass of a gap class closed under subgroups is a gap class.
    For the second part add the class in Lemma~\ref{lem:start}(4) to $\X$ and use $\beta=1/4$.
\end{proof}

\section{Quotients of unbounded Hirsch length}\label{sec:dim}

\begin{proof}[Proof of Theorem~\ref{th:dim}]
    Let $M_i$ be the kernel of the action of $Q_i$ on $V_{L_i}$, and let $E_i\le M_i$ be the finite subgroup from Lemma~\ref{lem:kernel}.
    The representation of $Q_i$ on $V_{L_i}$ is a direct sum of irreducible ones, because its image is finite.
    So $Q_i/M_i$ embeds in a product of groups in $\X$, while $M_i/E_i$ is nilpotent.
    Hence $Q_i/E_i$ belongs to $\mathcal N\circ\X$, where $\mathcal N$ is the class of nilpotent groups.

    Suppose that $G$ is $\beta$-slow along an infinite set.
    Let $\overline G$ be the quotient of $G$ by the intersection of the kernels of the maps $G\to Q_i/E_i$.
    By Theorem~\ref{th:prod} and Lemma~\ref{lem:start}(1), $\mathcal N\circ\X$ is a strong $\beta$-gap class, so $\overline G$ is virtually nilpotent.
    Then $h(Q_i)=h(Q_i/E_i)\le h(\overline G)$ for all $i$, a contradiction.
    The same proof with all radii gives the last statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:four}]
    Let $Q_i$ be virtually nilpotent quotients of $G$ with $h(Q_i)\to\infty$, and let $L_i$ be nilpotent normal subgroups of finite index in $Q_i$.
    Let $V$ be an irreducible constituent of $V_{L_i}$ and let $H$ be the preimage of $L_i$ in $G$.
    Then $H$ acts trivially on $V$ and $V$ is a quotient of $H_1(H,\C)$, so $H^1(G,V)\ne0$ by Lemma~\ref{lem:coh}(1).

    If the dimensions of all these constituents are bounded by some $D$, then Theorem~\ref{th:dim} and Lemma~\ref{lem:start}(2) give $\gamma_S(r)\ge\exp(c\sqrt r)$ for large $r$, and the upper limit in \eqref{eq:four} is infinite.
    Otherwise there are constituents of dimensions $d_j\to\infty$.
    Let $r_j$ be the radii from Theorem~\ref{th:one} and $\ell_j=\log\log\gamma_S(r_j)$.
    Then $r_j\to\infty$ and $\ell_j\ge\log d_j-1$.
    On the other hand $\ell_j\le\log r_j+O(1)$, so $\log\ell_j\le\log\log r_j+O(1)$.
    Therefore
    $$
    \log r_j\le C(\log d_j)^4\log\log d_j\le C'\ell_j^4\log\ell_j\le C''\ell_j^4\log\log r_j
    $$
    for large $j$, with universal constants.
    This proves \eqref{eq:four} with any $\varepsilon<1/C''$.
\end{proof}

\section{Virtual first Betti numbers}\label{sec:betti}

First we identify the quotient which realizes finite Hirsch length.
Lemma 4.1 of \cite{BTY2026} allows one to take characteristic kernels in the supremum defining their dimension.
Here we obtain a single quotient with a factorization property and with no growth assumption.
Call a group \emph{reduced} here if it has no nontrivial finite normal subgroup.

\begin{proposition}\label{prop:canonical}
    Let $G$ be finitely generated with $\hd(G)<\infty$.
    There is a characteristic subgroup $N$ such that $Q=G/N$ is reduced and virtually nilpotent, $h(Q)=\hd(G)$, and every reduced virtually nilpotent quotient of $G$ factors through $Q$.
    For every finite-index subgroup $H$ of $G$ we have
    $$
    b_1(H)=b_1(HN/N).
    $$
    In particular $\vb(G)=\vb(Q)$.
    Inflation identifies $\operatorname{Irr}_1(Q)$ with $\operatorname{Irr}_1(G)$ and preserves the first cohomology groups of these representations.
\end{proposition}

\begin{proof}
    Take a virtually nilpotent quotient of maximal Hirsch length and divide out its largest finite normal subgroup.
    Such a subgroup exists by the ascending chain condition and closure of finite normal subgroups under products.
    The result $Q=G/N$ is reduced and still has maximal Hirsch length.

    Let $G/K$ be any virtually nilpotent quotient.
    The group $G/(N\cap K)$ embeds in $Q\times G/K$, so it is virtually nilpotent and
    $$
    h(Q)+h(N/(N\cap K))=h(G/(N\cap K))\le h(Q).
    $$
    Thus the image of $N$ in $G/K$ is finite, hence trivial if $G/K$ is reduced.
    Consequently $N$ is the intersection of the kernels of all reduced virtually nilpotent quotients, so it is characteristic.

    Let $H_0$ be the core of $H$ in $G$.
    The kernel $I$ of the map from $H_0$ to its abelianization modulo torsion is normal in $G$ and $G/I$ is virtually abelian.
    Since $N$ has finite image there and $H_0/I$ is torsion-free, $N\cap H_0\le I$.
    Every homomorphism from $H$ to $\C$ therefore vanishes on $N\cap H_0$, hence also on $N\cap H$.
    This proves the equality of Betti numbers, and taking preimages of finite-index subgroups of $Q$ gives the assertion about $\vb$.

    Now let $V\in\operatorname{Irr}_1(G)$ and take $H=\ker\rho$ for the corresponding representation.
    Since $[N,H]\le N\cap H\le I$, the group $N$ acts trivially on $H_1(H,\C)$.
    By Lemma~\ref{lem:coh}(1) this module maps onto $V$, so $N$ acts trivially on $V$.
    Every cocycle restricts to a homomorphism on $H$ and thus vanishes on $N$ by the same argument applied coordinatewise.
    It therefore descends to $Q$.
    Conversely, inflation along a surjection preserves irreducibility and injects first cohomology, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:betti}]
    By assumption $G$ is $1/2$-slow along some infinite set.

    (1)$\Rightarrow$(2)$\Rightarrow$(4).
    Use parts (3) and (2) of Lemma~\ref{lem:coh}.
    Clearly (4) implies (3).

    (3)$\Rightarrow$(1).
    Suppose that $\hd(G)=\infty$.
    Take virtually nilpotent quotients $Q_i$ of $G$ with $h(Q_i)\to\infty$, and choose $L_i$ as before.
    As in the proof of Theorem~\ref{th:four}, the irreducible constituents of $V_{L_i}$ belong to $\operatorname{Irr}_1(G)$, so their dimensions are bounded.
    By Theorem~\ref{th:dim} and Lemma~\ref{lem:start}(2) the group $G$ is not $1/2$-slow along any infinite set, a contradiction.

    (1)$\Rightarrow$(5).
    Take the characteristic subgroup $N$ of Proposition~\ref{prop:canonical}.
    By Lemma~\ref{lem:ext} it is finitely generated.
    Suppose that some subgroup $H$ of finite index in $N$ has $b_1(H)>0$.
    Intersecting the finitely many subgroups of $N$ of index $[N:H]$ gives a characteristic subgroup of finite index whose first Betti number is still positive.
    Thus we may assume that $H$ is characteristic in $N$.
    Let $I$ be the kernel of the map from $H$ to $H/[H,H]$ modulo torsion.
    Then $I$ is normal in $G$, and $G/I$ is virtually nilpotent by Lemma~\ref{lem:ext}(2), since $N/I$ is virtually abelian.
    But $h(G/I)=h(G/N)+b_1(H)>\hd(G)$, a contradiction.

    (5)$\Rightarrow$(1).
    Let $G/K$ be virtually nilpotent.
    The group $NK/K$ is a finitely generated virtually nilpotent quotient of $N$.
    If it were infinite, it would have a subgroup of finite index with a homomorphism onto $\Z$, and $\vb(N)$ would be positive.
    So it is finite and $h(G/K)=h(G/NK)\le h(G/N)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dich}]
    Infinite finitely generated virtually nilpotent groups are virtually indicable, and $\vb(G)\le h(G)$ for a virtually nilpotent group $G$ by Lemma~\ref{lem:coh}(3).
    This gives one implication.
    For the other let $G$ be $\beta$-slow.
    It satisfies the assumption of Theorem~\ref{th:betti}, so by (2) there is $N$ as in Theorem~\ref{th:betti}(5).
    It is $\beta$-slow and not virtually indicable, hence finite by (1).
    So $G$ is virtually nilpotent by Lemma~\ref{lem:ext}(2).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:red}]
    Infinite finitely generated virtually nilpotent groups are virtually indicable, so (1) implies (2), and (2) implies (3).
    To deduce (1) from (2), let $G$ have small growth.
    Then $\hd(G)<\infty$ by Theorem~\ref{th:four}.
    Small growth implies the growth assumption of Theorem~\ref{th:betti}, so there is $N$ as in Theorem~\ref{th:betti}(5).
    It has small growth and is not virtually indicable, hence is finite by (2).
    So $G$ is virtually nilpotent.

    The proof that (3) implies (1) is that of \cite[Corollary 1.1]{BTY2026}.
    Suppose $G$ has small growth and is not virtually nilpotent.
    Then $G$ has intermediate growth by Gromov's theorem.
    By \cite[Theorem 3.3]{Gr2026} either some finitely generated subgroup of $G$ has a just-infinite quotient $J$ which is not virtually nilpotent, or $G$ has a quotient $Q$ with $\hd(Q)=\infty$.
    The second case is excluded by Theorem~\ref{th:four}.
    In the first case $J$ has small growth, so by (3) a finite-index subgroup maps onto $\Z$.
    Its core $H$ still has infinite abelianization.
    Since $J$ is just-infinite, $[H,H]=1$ and $J$ is virtually abelian, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
    Let $N$ be the intersection of the kernels of all homomorphisms from $G$ to groups in $\X$.
    Then $G/N$ is virtually nilpotent, because $\X$ is a strong $\beta$-gap class, and $N$ is finitely generated by Lemma~\ref{lem:ext}.
    So $P=G/[N,N]$ is an extension of a finitely generated abelian group by a virtually nilpotent group, and it is virtually nilpotent by Lemma~\ref{lem:ext}(2).

    Let $V$ be an irreducible representation of $G$ with finite image in $\X$.
    It is trivial on $N$.
    Every cocycle $b:G\to V$ restricts to a homomorphism on $N$, so it vanishes on $[N,N]$, and $b(xy)=b(x)+\rho(x)b(y)=b(x)$ for $y\in[N,N]$.
    Hence $b$ comes from $P$ and $H^1(G,V)\cong H^1(P,V)$.
    By Lemma~\ref{lem:coh} applied to $P$ the sum in the theorem is at most $\vb(P)\le\hd(P)=h(P)<\infty$.
\end{proof}

\begin{remark}
    Suppose that $\hd(G)=\infty$ and that $G$ satisfies the growth assumption of Theorem~\ref{th:betti}.
    Then $\operatorname{Irr}_1(G)$ contains representations of arbitrarily large dimension.
    By Theorem~\ref{th:finite} and Corollary~\ref{cor:classes}, for given $D,e,s$ only finitely many elements of $\operatorname{Irr}_1(G)$ have image in the class $\mathcal E$ of Corollary~\ref{cor:classes}.
    So a counterexample to the gap conjecture with $\hd=\infty$ needs finite linear groups which leave every such class.
\end{remark}

\section{An example of intermediate growth}\label{sec:example}

Let $\Gg$ be the first Grigorchuk group, acting on the binary rooted tree.
Let $X_n$ be the $n$th level of the tree, so $|X_n|=2^n$ and $\Gg$ is transitive on $X_n$.
Let $X$ be the $\Gg$-orbit of the rightmost infinite ray, and let
$$
W=\Z\wr_X\Gg=\Z[X]\rtimes\Gg,
$$
where $\Z[X]$ is the free abelian group with basis $X$.
Bartholdi and Erschler \cite[Theorem 5.3]{BE2012} proved that the growth of $W$ is equivalent to $\exp(r^{\alpha_0}\log r)$, where $\alpha_0=\log2/\log\eta\approx0.7674$ and $\eta$ is the positive root of $\eta^3-\eta^2-2\eta-4$.
In the terminology of \cite{Gr2026}, a group is \emph{strongly infinitely residually virtually nilpotent} if it has a descending sequence $W=W_0\ge W_1\ge\cdots$ of normal subgroups with trivial intersection and virtually nilpotent quotients such that $W_n/W_{n+1}$ is finite for even $n$ and free abelian of positive finite rank for odd $n$.
It is \emph{infinitely residually virtually nilpotent} if it has a descending sequence of normal subgroups with trivial intersection and virtually nilpotent quotients whose Hirsch lengths tend to infinity.

\begin{proposition}\label{prop:example}
    The group $W$ is strongly infinitely residually virtually nilpotent, and $\vb(W)=\hd(W)=\infty$.
\end{proposition}

\begin{proof}
    Let $\St(n)$ be the kernel of the action of $\Gg$ on $X_n$, and let $\pi_n:\Z[X]\to\Z[X_n]$ be the homomorphism induced by the map which sends a ray to its vertex of level $n$.
    This map is onto because $\Gg$ is transitive on $X_n$.
    Let
    $$
    \begin{aligned}
        N_n&=\{(f,g):\pi_n(f)=0,\ g\in\St(n)\},\\
        M_n&=\{(f,g):\pi_n(f)=0,\ g\in\St(n+1)\}.
    \end{aligned}
    $$
    The subgroup $N_n$ is the kernel of the natural map from $W$ onto $\Z[X_n]\rtimes(\Gg/\St(n))$.
    The group $M_n$ is the intersection of $N_n$ with the kernel of the action of $W$ on $X_{n+1}$, hence is normal in $W$.
    We have $N_n\ge M_n\ge N_{n+1}$.
    The quotient $N_n/M_n\cong\St(n)/\St(n+1)$ is finite.
    The quotient $M_n/N_{n+1}$ is isomorphic to the kernel of $\Z[X_{n+1}]\to\Z[X_n]$, because $\St(n+1)$ acts trivially on $X_{n+1}$, so it is free abelian of rank $2^n$.
    Both $W/N_n$ and $W/M_n$ are virtually abelian of Hirsch length $2^n$, with finite acting groups $\Gg/\St(n)$ and $\Gg/\St(n+1)$, respectively.

    Let $(f,g)$ be in all $N_n$.
    Then $g=1$, and since the points in the support of $f$ have different vertices on some level, $f=0$.
    To start the sequence take $B=\Z[X]\rtimes\St(1)$.
    Then $W/B$ has order two and $B/N_1\cong\Z[X_1]$ is free abelian of rank two.
    Thus $W,B,N_1,M_1,N_2,M_2,\ldots$ is a sequence as required.
    The preimage of $\Z[X_n]$ in $W$ has finite index and maps onto $\Z^{2^n}$, so $\vb(W)=\infty$, and $\hd(W)=\infty$ by Lemma~\ref{lem:coh}(3).
\end{proof}

Hence the exponent $\alpha$ in \cite[Question 4.4]{BTY2026} is at most $\alpha_0$.
The group $W$ is amenable by subexponential growth and cannot be elementary amenable by \cite[Theorem 3.2]{Ch1980}.
So there are infinitely residually virtually nilpotent groups, also in the strong sense, which have intermediate growth and are amenable but not elementary amenable.
This answers the parts of \cite[Problem 2]{Gr2026} which concern these two classes.
The other parts of that problem remain open here, because $W$ contains the just-infinite group $\Gg$ of intermediate growth.


\begin{thebibliography}{99}
    \bibitem{BE2012} L. Bartholdi and A. Erschler, {\it Growth of permutational extensions}, Invent. Math. {\bf 189} (2012), 431--455. Cited from \href{https://arxiv.org/abs/1011.5266v2}{arXiv:1011.5266v2}.

    \bibitem{BTY2026} L. Bartholdi, M. Tointon and A. Yadin, {\it A reduction of the (slightly weakened) gap conjecture}, \href{https://arxiv.org/abs/2612.27599v1}{arXiv:2612.27599v1} (2026).

    \bibitem{Ch1980} C. Chou, {\it Elementary amenable groups}, Illinois J. Math. {\bf 24} (1980), 396--407.

    \bibitem{EM2025} S. Eberhard and E. Maini, {\it The growth of residually soluble groups}, to appear in Proc. Amer. Math. Soc., \href{https://arxiv.org/abs/2511.07018v2}{arXiv:2511.07018v2} (2026).

    \bibitem{EMST2026} S. Eberhard, E. Maini, L. Sabatini and G. Tracey, {\it Diameter bounds for arbitrary finite groups and applications}, \href{https://arxiv.org/abs/2604.15303v3}{arXiv:2604.15303v3} (2026).

    \bibitem{Gr1989} R. I. Grigorchuk, {\it On the Hilbert--Poincar\'e series of graded algebras associated with groups}, Mat. Sb. {\bf 180} (1989), 207--225 (Russian). English translation in Math. USSR-Sb. {\bf 66} (1990), 211--229.

    \bibitem{Gr2014} R. Grigorchuk, {\it On the gap conjecture concerning group growth}, Bull. Math. Sci. {\bf 4} (2014), 113--128. \href{https://doi.org/10.1007/s13373-012-0029-4}{doi:10.1007/s13373-012-0029-4}.

    \bibitem{Gr2026} R. Grigorchuk, {\it On the reduction of GAP Conjecture to certain classes of groups and around}, \href{https://arxiv.org/abs/2611.16279v1}{arXiv:2611.16279v1} (2026).

    \bibitem{Gu2026} A. Gupta, {\it Log-squared and stretched-exponential one-radius growth gaps for finitely generated groups}, \href{https://zenodo.org/records/25223354}{Zenodo preprint, version 1} (2026).

    \bibitem{LM1991} A. Lubotzky and A. Mann, {\it On groups of polynomial subgroup growth}, Invent. Math. {\bf 104} (1991), 521--533.

    \bibitem{Mi1968} J. Milnor, {\it Growth of finitely generated solvable groups}, J. Differential Geometry {\bf 2} (1968), 447--449.

    \bibitem{NP2011} N. Nikolov and L. Pyber, {\it Product decompositions of quasirandom groups and a Jordan type theorem}, J. Eur. Math. Soc. {\bf 13} (2011), 1063--1077.

    \bibitem{Ti1972} J. Tits, {\it Free subgroups in linear groups}, J. Algebra {\bf 20} (1972), 250--270.

    \bibitem{Wo1968} J. A. Wolf, {\it Growth of finitely generated solvable groups and curvature of Riemannian manifolds}, J. Differential Geometry {\bf 2} (1968), 421--446.

    \bibitem{Ze1990} E. I. Zelmanov, {\it Solution of the restricted Burnside problem for groups of odd exponent}, Izv. Akad. Nauk SSSR Ser. Mat. {\bf 54} (1990), 42--59 (Russian). English translation in Math. USSR-Izv. {\bf 36} (1991), 41--60.

    \bibitem{Ze1991} E. I. Zelmanov, {\it A solution of the restricted Burnside problem for $2$-groups}, Mat. Sb. {\bf 182} (1991), 568--592 (Russian). English translation in Math. USSR-Sb. {\bf 72} (1992), 543--565.
\end{thebibliography}
\end{document}